\documentclass[11pt]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[margin=1.04in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,pdfauthor={Peter Graham},pdftitle={Hessian reconstruction of a general plane quintic}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\DeclareMathOperator{\adj}{adj}
\DeclareMathOperator{\tr}{tr}
\newcommand{\PP}{\mathbb P}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\ZZ}{\mathbb Z}
\title{Hessian reconstruction of a general plane quintic}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{December 2, 2026\\[2pt] \small Zenodo archive: \url{https://doi.org/10.5281/zenodo.24780911}\\
\small \href{https://github.com/6/clank-lab/tree/ternary-quintic-hessian-v1/results/ternary-quintic-hessian/checks}{Computer checks}}

\begin{document}
\maketitle

\begin{abstract}
A general plane quintic is determined up to scalar, in fixed coordinates, by the determinant of its matrix of second derivatives. We prove that the Hessian map from ternary quintics to ternary forms of degree nine is birational onto its image over every algebraically closed field of characteristic zero. Ciro Ciliberto and Giorgio Ottaviani conjectured this birationality and proved it for plane curves of degree four and of every degree at least six, with an arithmetic appendix by Jerson Caro and Juanita Duque-Rosero. The quintic result completes the ternary case of their conjecture. The differential of the Hessian map puts linear conditions on the adjugate of the Hessian matrix. A computation modulo 101 at one quintic with integer coefficients shows that, for a general quintic, these conditions determine the adjugate up to scalar. Every quintic with the same Hessian therefore has the same adjugate up to scalar, and taking the adjugate again recovers the quintic.

This work has not yet been reviewed by experts. The proofs, computations, code and text were produced by AI models from OpenAI and Anthropic, working under the author's direction.
\end{abstract}

\section{Introduction}
Let $k$ be an algebraically closed field of characteristic zero and write
$S_d=k[x_0,x_1,x_2]_d$ for the space of homogeneous forms of degree $d$.
For $f\in S_5$, put $H_f=(\partial_i\partial_j f)_{0\leq i,j\leq 2}$
and $F(f)=\det H_f\in S_9$. For a smooth plane quintic $f=0$, the
Hessian curve $F(f)=0$ is a classical covariant of the curve, and it meets
the quintic at its inflection points.
The question is whether a general curve can be recovered from its Hessian.

\begin{theorem}\label{thm:main}
The rational map $h_{5,2}\colon\PP(S_5)\dashrightarrow\PP(S_9)$ given by
$[f]\mapsto [F(f)]$ is birational onto its image. In particular, for a general
quintic $f$, every quintic with Hessian determinant proportional to $F(f)$
by a nonzero scalar is proportional to $f$.
\end{theorem}
\noindent We do not allow a change of coordinates: the Hessian of $g$ must
equal, up to scalar, the Hessian of $f$ itself.

For $r\geq1$ and $d\geq3$, let $h_{d,r}$ be the Hessian map sending a
form of degree $d$ in $r+1$ variables to its Hessian determinant, a form
of degree $(r+1)(d-2)$; thus $d$ is the degree and $\PP^r$ the ambient
space, and Theorem~\ref{thm:main} concerns $h_{5,2}$. Ciliberto and
Ottaviani write \cite[Remark~7.4]{CO}: ``We conjecture that the Hessian
map $h_{d,r}$ is birational onto its image for $d\geq3$, $r\geq2$,
except for $h_{3,2}$, but so far we have not been able to prove it.''
The exception is classical: $h_{3,2}$ is dominant and generically $3:1$
\cite[Theorem~5.7]{CO}. Their Corollary~7.3 gives generic finiteness
throughout the conjectured range. Their Theorem~6.5 treats general forms
of Waring rank $r+2$, proving birationality onto the image of the
restricted map, and Theorem~6.6 gives birationality for cubic surfaces. Outside the conjectured range, their Theorem~2.8 treats binary
forms ($r=1$) of degree at least five. For plane curves their subsequent
Theorem~1.1 \cite{COplane} proves birationality for every $d\geq4$
with $d\neq5$, and they add \cite[\S1, after Theorem~1.1, p.~983]{COplane}:
``We think the assumption $d\neq5$ can be removed but our proof does not
work in this case.'' Theorem~\ref{thm:main} supplies degree five. In
the appendix to \cite{COplane}, titled ``Integral points on two elliptic
curves'', Caro and Duque-Rosero determine in Theorems~A.1 and~A.2 all
integer solutions of two cubic equations in two variables; the proof of
\cite[Theorem~1.1]{COplane} uses them to verify a numerical hypothesis
of its birationality criterion.

Two earlier arguments were withdrawn or corrected. Dimca and Sticlaru
state birationality for plane quartics as Theorem~1.3 of
arXiv:2111.01087v1; a journal article with the same title appeared as
\cite{DS}. The arXiv version was withdrawn on February 21, 2024 with the
comment ``The proofs of our results are incomplete. Indeed, the generic
injectivity should be shown not only for the restriction of the Hessian
map to the transversal, but for the restriction to the much bigger set,
union of all orbits of points in the transversal''. Beorchia's first
version \cite[Theorem~1.1, Theorem~4.2 and Corollary~4.5]{Be1} claimed
injectivity for degree $d\geq4$ on the locus of curves with smooth
Hessian. In the revision \cite{Be2}, Proposition~4.3 replaces
Theorem~4.2 and reaches its conclusion only under an additional
hypothesis. Beorchia writes in the revised abstract that ``The conjecture
has recently been proved in [5]'' and in the introduction that ``The case
$d\geq4$ has been proved in [5]''. Her reference~[5] is the plane paper
of Ciliberto and Ottaviani \cite{COplane}, whose Theorem~1.1 (p.~983)
gives the range ``for any $d\geq4$, $d\neq5$''.
In another dimension, Bricalli proves that a general cubic threefold of
Waring rank six is determined by its Hessian among smooth cubic
threefolds \cite[Theorem~C]{Br}.

\paragraph{Proof overview.}
The derivative of a determinant pairs the adjugate matrix with the
derivative of the original matrix. For a given tangent space to the
image, this puts linear conditions on an unknown symmetric matrix of
sextics. The computation in Section~\ref{sec:verification} proves that,
for a general quintic, these conditions determine a line of such
matrices. Every preimage of the same smooth image point supplies an
adjugate on that line. Taking its adjugate a second time recovers the
input up to scalar. A computation at one quintic $f_0$ cannot alone show
that the general fiber is a point: preimages of points near $F(f_0)$ may
tend to quintics whose Hessian vanishes identically, where the map is
undefined \cite[Remark~7.4]{CO}. So we use $f_0$ only to show that two
rank conditions hold on a nonempty open set, and argue about every
preimage of every point of an open subset of the image.

\section{Reconstruction from the tangent space}
Write $V=S_5$, $W=S_9$, and let $Y=\overline{F(V)}\subset W$ carry its
reduced structure. It is an irreducible cone. Put $C_f=\adj(H_f)$,
the adjugate of $H_f$, a symmetric matrix of sextics (since $H_f$ is
symmetric, it is also the cofactor matrix). For a linear subspace $T\subset W$ let
\[
 K(T)=\{A\in\operatorname{Sym}_3(S_6)\mid
            \tr(AH_u)\in T\text{ for every }u\in V\}.
\]
Here $\operatorname{Sym}_3(S_6)$ denotes the space of symmetric
$3\times3$ matrices with entries in $S_6$. It has dimension $6\cdot28=168$.
Jacobi's formula for the derivative of a determinant,
$d\det(X)(Z)=\tr(\adj(X)Z)$, gives
\begin{equation}\label{eq:jacobi}
 dF_f(u)=\tr(C_f H_u),\qquad C_f\in K(dF_f(V)).
\end{equation}

\begin{lemma}\label{lem:open}
For general $f\in V$ the determinant $F(f)$ is nonzero, the differential has
rank $21$, and $K(dF_f(V))=k C_f$.
\end{lemma}
\begin{proof}
In monomial bases let $D$ be the $21\times55$ matrix with rows
$dF_f(u)$ for the basis quintics $u$. Its entries are polynomials with
integer coefficients in the coefficients of $f$. Choose $21$ columns
$B$ and let $\Delta=\det D_B$. On the chart $\Delta\ne0$, $D$ has rank
$21$, so $dF_f$ is injective and the row space is $dF_f(V)$. Call the
other $34$ columns the free columns. The annihilator of the row space
has a basis of normals $n_q$, indexed by the free columns $q$: on the
free columns $n_q$ is the $q$th unit vector, and on $B$ it has
coordinates $-D_B^{-1}D_{:,q}$.

Write $\langle n,w\rangle$ for the dot product of $n\in k^{55}$ with the
coefficient vector of $w\in S_9$ in the monomial basis.
For each basis quintic $u$ and each $q$, impose
$\langle n_q,\tr(AH_u)\rangle=0$. The resulting matrix $M$ of
$21\cdot34=714$ rows and $168$ columns has kernel $K(dF_f(V))$.
Its entries are regular functions on $\Delta\ne0$, with denominators
powers of $\Delta$.

Section~\ref{sec:verification} specifies a quintic $f_0$ with integer
coefficients and columns $B$ for which $\Delta(f_0)\equiv75\pmod{101}$.
Thus $D_B(f_0)$ is invertible over $\ZZ_{(101)}$, the localization
of $\ZZ$ at $101$. Forming the normals and then $M(f_0)$ commutes
with reduction modulo $101$. The minor $\det M_{I,J}$ of
Section~\ref{sec:verification}, with $167$ rows, has residue $61$ at
$f_0$, so it is nonzero over $\QQ$.
The two minors $\Delta$ and $\det M_{I,J}$ are therefore nonzero at
$f_0$ over $k$, since $k$ contains $\QQ$. Their simultaneous
nonvanishing defines a nonempty open set. The computation of
Section~\ref{sec:verification} also checks $F(f_0)\ne0$ modulo $101$.
Intersect with the open set $F(f)\ne0$. There $C_f\ne0$, so
\eqref{eq:jacobi} bounds the rank of $M$ above by $167$.
The minor gives the reverse inequality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The generic rank of $dF$ is $21$ by Lemma~\ref{lem:open}.
By generic smoothness in characteristic zero (Hartshorne, \emph{Algebraic
Geometry}, III, Corollary~10.7), this rank equals $\dim Y$, so $\dim Y=21$.
Since $F(V)$ is dense in $Y$, it meets the nonempty smooth locus
$Y_{\mathrm{sm}}$. Thus $F^{-1}(Y_{\mathrm{sm}})$ is nonempty open in
$V$, and its intersection $U$ with the open set of the lemma is dense in
$V$. By constructibility, $F(U)$ contains a dense open
subset $G\subset Y$. Fix $y\in G$ and take $f\in U$ with $F(f)=y$.
The inclusion $dF_f(V)\subset T_yY$ is an equality by dimension.

For any $g\in V$ with $F(g)=y$, functoriality of the tangent map gives
$dF_g(V)\subset T_yY$, regardless of the rank at $g$. By
\eqref{eq:jacobi}, $C_g\in K(T_yY)=kC_f$. Since $y\ne0$,
$C_g=\lambda C_f$ for some $\lambda\in k^\times$. For a $3\times3$
matrix $H$, $\adj(\adj H)=(\det H)H$. Hence $yH_g=\lambda^2yH_f$.
Cancel $y$ in the polynomial ring and apply the homogeneous Euler
identity $x^{\mathsf T}H_f x=5\cdot4 f$. This gives $g=\lambda^2 f$.
Since $F$ is homogeneous of degree three in the input coefficients,
the affine fiber consists exactly of the $\mu f$ with $\mu^3=1$.

The projection $Y\setminus\{0\}\to\PP(Y)$ is open because over each standard
projective chart it is a product projection with fiber $k^\times$.
Thus the image of $G$ is dense open. If $F(g)=c y$ for $c\ne0$,
rescale $g$ by a cube root of $c^{-1}$ to obtain a member of the
affine fiber. Every projective fiber over this open set is therefore
a singleton. These are the full fibers on the domain of $h_{5,2}$, since
$[g]$ ranged over all classes whose Hessian determinant $F(g)$ is nonzero
in $S_9$. The map is generically finite between varieties of
dimension $20$. In characteristic zero its function-field extension
is separable, so its degree is the number of points of a general
geometric fiber. That degree is one.
\end{proof}

\section{Computational verification}\label{sec:verification}
In each degree $e$ order the monomials
$x_0^a x_1^b x_2^{e-a-b}$ by increasing $a$, then by increasing $b$.
In that order the coefficients of the quintic $f_0$, which are
integers, are
\[
 (69,5,28,45,49,3,24,70,54,47,7,24,94,95,33,71,38,1,28,80,2).
\]
All indices below start at zero. Write $[i,j]$ for the list of integers
from $i$ through $j$, inclusive. Use the tangent columns
$B=[0,17]\cup\{19,20,27\}$ in increasing order.
Order the rows of $M$ by $(u,q)$, with $u$ the outer index and the free
column $q$ increasing. Order its columns by $(i,j,z)$ with
$ij=00,01,02,11,12,22$ and $z$ a degree-six basis monomial.
The entry in row $(u,q)$ and column $(i,j,z)$ is
\[
 (2-\delta_{ij})\langle n_q,z\,\partial_i\partial_j u\rangle.
\]
Take columns $J=[0,166]$ and rows $I$ of $M$ in increasing order, where
\[
 \begin{split}
 I={}&[0,26]\cup[34,60]\cup[68,94]\cup[102,103]\cup[204,230]\\
    &{}\cup[238,264]\cup[272,273]\cup[374,400]\cup\{408\}.
 \end{split}
\]
The two minors are fixed by these index sets alone. Their values in $\mathbb F_{101}$ are
\[
        \det D_B=75,\qquad \det M_{I,J}=61.
\]

The code and data accompany this paper in the
\href{https://github.com/6/clank-lab/tree/ternary-quintic-hessian-v1/results/ternary-quintic-hessian}{result
folder}.\footnote{\url{https://github.com/6/clank-lab/tree/ternary-quintic-hessian-v1/results/ternary-quintic-hessian}}
From that folder, the command \texttt{sh checks/check.sh} runs two
Python programs that use only the standard library, in about a second.
The first, \texttt{checks/verify\_rank.py}, works modulo $101$. It
computes $H_{f_0}$ and its cofactors from the coefficients. It checks
each derivative row a second way, using $(F(f_0+u)-F(f_0-u))/2-F(u)$,
which extracts the linear term of the cubic $F(f_0+tu)$. It verifies
that $F(f_0)$ and $C_{f_0}$ are nonzero, that the $n_q$ annihilate the
rows of $D$, and that $M$ annihilates the coefficient vector of
$C_{f_0}$. Elimination recovers the displayed minors, and the command
compares the whole output with \texttt{data/witness-101.txt}. The
second, \texttt{checks/exact\_minors.py}, computes $D$ over $\ZZ$ by
multilinearity of the determinant in its columns: $\Delta(f_0)$ is a
$407$-bit integer $\equiv75\pmod{101}$. It then solves for the normals
over $\QQ$, checks $MC_{f_0}=0$ exactly, and after reduction modulo
$101$ obtains $\det M_{I,J}=61$.

The command \texttt{python3 checks/verify\_rank.py $e$ 101} runs the
same test in degree $e=3$ or $4$, at a form whose coefficients the
checker derives from SHA-256 hashes. In degree three the differential
is already surjective onto $S_3$, so there are no constraints and the
kernel is all of $\operatorname{Sym}_3(S_2)$, of dimension $36$, consistent
with $h_{3,2}$ being dominant and generically $3:1$ \cite[Theorem~5.7]{CO}. In degree four the
kernel has dimension $1$, consistent with birationality of $h_{4,2}$
\cite[Theorem~1.1]{COplane}.

\end{document}